\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array}
\usepackage[a4paper,hcentering,textwidth=180mm,textheight=263mm,headsep=12pt,footskip=14pt]{geometry}
\usepackage{xcolor}
\definecolor{LinkBlue}{RGB}{0,0,255}
\definecolor{CiteRed}{RGB}{255,0,0}
\usepackage{etoolbox}
\usepackage{indentfirst}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=LinkBlue,citecolor=CiteRed,
  urlcolor=CiteRed,linktoc=all]{hyperref}
\hypersetup{pdftitle={On Berstein's Conjecture for the Lagrange Spectrum},pdfauthor={Zerui Lu and Qiyue Tang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\clamp}{\operatorname{clip}}
\usepackage{embedfile,fvextra}
\allowdisplaybreaks[2]

\makeatletter
\pretocmd{\@setauthors}{\color{black}}{}{\PackageError{ams-layout}{Author color patch failed}{}}
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip32\p@}{}{\PackageError{ams-layout}{Top spacing patch failed}{}}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep24\p@}{}{\PackageError{ams-layout}{Author spacing patch failed}{}}
\patchcmd{\@setabstracta}{\skip@20\p@}{\skip@17\p@}{}{\PackageError{ams-layout}{Abstract spacing patch failed}{}}

\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@15\p@}{}{\PackageError{ams-layout}{Title spacing patch failed}{}}
\patchcmd{\@starttoc}{\addvspace{32\p@\@plus14\p@}}{\addvspace{8\p@\@plus4\p@}}{}{\PackageError{ams-layout}{Contents spacing patch failed}{}}
\def\l@section{\@tocline{1}{0pt}{1pc}{1.7em}{\fontsize{9}{10}\selectfont\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2pc}{2.5em}{\fontsize{8.5}{9.15}\selectfont}}
\patchcmd{\@tocline}{\hfil\hbox to\@pnumwidth}
  {\ifnum#1=2\relax
    \begingroup\color{black}\setbox\z@=\hbox to 0.75em{\hss\normalfont.\hss}\leaders\copy\z@\hskip 0pt plus 1fill\relax\endgroup
  \else\hfil\fi\hbox to\@pnumwidth}
  {}{\PackageError{ams-layout}{Contents leaders patch failed}{}}
\patchcmd{\subsection}{\z@}{\parindent}
  {}{\PackageError{ams-layout}{Subsection indentation patch failed}{}}
\def\@setaddresses{\par
  \nobreak \begingroup
\footnotesize
  \def\author##1{\nobreak\addvspace\bigskipamount}%
  \def\\{\unskip, \ignorespaces}%
  \interlinepenalty\@M
  \def\address##1##2{\begingroup
    \par\addvspace\bigskipamount\indent
    \@ifnotempty{##1}{(\ignorespaces##1\unskip) }%
    {\scshape\ignorespaces##2}\par\endgroup}%
  \def\curraddr##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\curraddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      ##2\par}\endgroup}%
  \def\email##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\emailaddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily\href{mailto:##2}{\textcolor{LinkBlue}{##2}}\par}\endgroup}%
  \def\urladdr##1##2{\begingroup
    \def~{\char`\~}%
    \@ifnotempty{##2}{\nobreak\indent\urladdrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily##2\par}\endgroup}%
  \addresses
  \endgroup
}
\apptocmd{\@adjustvertspacing}{%
  \abovedisplayskip=.77\abovedisplayskip
  \belowdisplayskip=.77\belowdisplayskip
  \abovedisplayshortskip=.77\abovedisplayshortskip
  \belowdisplayshortskip=.77\belowdisplayshortskip
}{}{\PackageError{ams-layout}{Display spacing patch failed}{}}
\AtBeginDocument{\normalsize}
\makeatother

\begin{document}
\embedfile[filespec=Berstein.sage,mimetype=text/plain,desc={Complete certificate and input data}]{\jobname-payload.sage}
\title[On Berstein's conjecture for the Lagrange spectrum]{On Berstein's Conjecture for the Lagrange Spectrum}
\author{Zerui Lu}
\address{Dalian University of Technology, Dalian 116024, Liaoning, China}
\email{2479225756@qq.com}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{December 24, 2026}
\begin{abstract}
We prove that the closed interval $[4.334469398088, 4.52079422584]$ is contained in the classical Lagrange spectrum.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{intro}
For a real number $x$ let $\|x\|=\min_{p\in\Z}|x-p|$. The classical Lagrange spectrum $L$ consists of the finite values
\[
 k(\alpha)=\limsup_{q\to\infty}\frac{1}{q\|q\alpha\|},
 \qquad \alpha\in\R\setminus\mathbb Q,
\]
where $q$ runs through the positive integers. Berstein asked whether $[4.1,4.52]\subset L$. We prove the following part of his conjecture.
\begin{theorem}\label{main}
The classical Lagrange spectrum contains the closed interval
\[
 [4.334469398088,\,4.52079422584].
\]
\end{theorem}
The interval extends $0.00079422584$ beyond Berstein's right endpoint. The part of his interval outside Theorem~\ref{main} is $[4.1,4.334469398088)$. All terminating decimals in the theorem and proof denote exact rational numbers.

\subsection{Historical background}
The companion Markov spectrum $M$ consists of the finite reciprocals of
$\inf_{(x,y)\in\Z^2\setminus\{(0,0)\}}|ax^2+bxy+cy^2|$ for real forms with $b^2-4ac=1$.
Markoff \cite{Markoff1,Markoff2} proved in 1879--1880 that the spectra coincide below $3$ and are discrete there. In this normalization their common values below $3$ are
$\sqrt{9-4/m^2}$, where $m$ is the largest coordinate of a positive integral solution of $x^2+y^2+z^2=3xyz$. They accumulate at $3$.

Perron \cite[\S1, (4)--(5)]{Perron1}, \cite[\S1]{Perron2} described the two problems by continued fractions. At a digit one adds that digit to the two tails read away from it. For $M$ one takes the supremum over all positions of a doubly infinite word. For $L$ one takes a limit superior along a one-sided expansion, with a finite backward tail. For example, in the two-sided word with a single $3$ and all other digits $2$, both tails at the $3$ have value $u=\sqrt2-1$, the positive solution of $u=1/(2+u)$. The height there is $3+2u$, whereas the heights tend to $2+2u$ to the right. Freiman \cite{Freiman68} exhibited an element of $M\setminus L$.

Hall's 1947 construction \cite{Hall} gives an interval by adding two sets of continued fractions. If $C_4$ consists of the fractions $[0;a_1,a_2,\ldots]$ with $1\le a_i\le4$, his sum formula is
\[
 C_4+C_4=[\sqrt{2}-1,4(\sqrt{2}-1)].
\]
Its length exceeds one. Translating such sums by central digits at least $5$ and repeating longer and longer parts of the two expansions gives $[6,\infty)\subset L$. In this range the other digits contribute local values below $6$. In the interval of Theorem~\ref{main}, even a digit $3$ away from the center can give too large a value.

The early improvements of the ray concerned different spectra. Freiman and Yudin \cite{FY} proved that every number above $5.118$ belongs to $M$. Hall \cite[Theorem~3.2]{Hall71} reduced this bound to $5.1007$ in the present normalization. For $L$, Freiman and Schecker obtained $[\sqrt{21},\infty)\subset L$ as recounted in \cite[\S1]{DMM}.

In 1973 Berstein studied the region from $4.1$ to $5.1$ by computation. We follow the account of Erazo, Matheus and Moreira \cite[pp.~2--4]{EMM} for the two predictions on p.~77 of \cite{Berstein}. The first was the finite interval conjecture above. Berstein located two gaps of $M$ with left endpoints $4.521039\ldots$ and $4.521715\ldots$, just beyond that interval. His other prediction was $[4.522,\infty)\subset L$. In 1975 Freiman \cite{Freiman75} determined the beginning of the maximal ray in $L$. The gap $(4.527829538\ldots,4.527829566\ldots)$ ends at the initial point of that ray. This gap rules out the proposed ray and leaves the finite interval question intact.

Moreira \cite{Moreira} proved the continuity, as a function of the upper cutoff, of the common Hausdorff dimension of the two truncated spectra. Delecroix, Matheus and Moreira \cite{DMM} gave an algorithm to approximate the spectra in Hausdorff distance and cited Berstein's conjecture as a motivation. Erazo, Jeffreys and Moreira \cite[p.~2]{EJM} studied local dimensions and the geometry of $M\setminus L$ on specified intervals. In their 2025 account they described Hall's ray as the only known continuous part of the spectra. More recently, Erazo, Matheus and Moreira \cite{EMM} found a gap near $4.080495$ and studied the boundaries near $4.5213$ and the beginning of Hall's ray. Neither full Hausdorff dimension nor a fixed positive error bound in Hausdorff distance excludes small gaps.

\subsection{Method}
Two paths in a finite directed graph determine continued fractions on either side of a central digit $3$. Adding their values to $3$ gives the height at the center. Each reversed prefix controls the change of scale at the next step. We keep the ratio of the two cylinder lengths, their relative orientation and the two distortion parameters. The idea of returning relative configurations to a given set occurs in the work of Moreira and Yoccoz \cite{MY} and in the covering criteria of Nassiri and Zareh Bidaki \cite{NZ}. Our return condition is a finite inclusion for closed intervals. The proof below derives it directly.

At each step we extend either the wider cylinder alone or both cylinders before rounding. A simultaneous extension avoids an intermediate loss at a change of scale. Section~\ref{cover} gives an algebraic bound for the two extensions with their common ratio constraint. Section~\ref{finite} gives the integer test for the return condition, and Section~\ref{results} reports the computations for the three graphs. To pass from the resulting central sums to $L$, we control every other digit and construct a single infinite expansion for each target. The article includes the source and input for the computer-assisted proof.

\section{The one-sided approximation constant}\label{cf}
For a positive integer $a$ put $f_a(x)=1/(a+x)$. A finite word $w=a_1\cdots a_j$ denotes a string of digits. Write $|w|=j$, $\rev w=a_j\cdots a_1$ and $f_w=f_{a_1}\circ\cdots\circ f_{a_j}$. The empty word gives the identity. Juxtaposition means concatenation, so $\rev w3$ means the reverse of $w$ followed by $3$. We write $[0;w]=f_w(0)$.

\begin{lemma}\label{perron}
For an infinite word $a_1a_2\cdots$ of positive integers the nested intervals
$f_{a_1\cdots a_n}([0,1])$ have exactly one common point $\alpha=[0;a_1,a_2,\ldots]$. It is irrational. For $n\ge1$ put
\[
 h_n=a_n+[0;a_{n+1},a_{n+2},\ldots]+[0;a_{n-1},\ldots,a_1],
\]
where the last term is zero for $n=1$. Then $k(\alpha)=\limsup_{n\to\infty}h_n$. Two tails beginning with the same $N$ digits differ by at most $2^{-2\lfloor N/2\rfloor}$, even when either tail terminates after those digits.
\end{lemma}
\begin{proof}
Set $(p_{-1},q_{-1})=(1,0)$, $(p_0,q_0)=(0,1)$ and $v_n=a_nv_{n-1}+v_{n-2}$ for $v=p,q$. For the empty word $(p_0+p_{-1}x)/(q_0+q_{-1}x)=x$. Substituting $1/(a_n+x)$ into the formula for $n-1$ gives by induction
\[
 f_{a_1\cdots a_n}(x)=\frac{p_n+p_{n-1}x}{q_n+q_{n-1}x},
 \qquad p_nq_{n-1}-q_np_{n-1}=(-1)^{n-1}.
\]
Indeed the determinant changes sign at each step. The endpoint difference in absolute value is $1/(q_n(q_n+q_{n-1}))$. Since $q_1\ge1$ and $q_{n+2}\ge2q_n$, this proves the asserted bound. The intervals are nested since $f_a([0,1])\subset[0,1]$. Their left endpoints form a nondecreasing sequence converging to their supremum, which belongs to every interval, and the lengths tend to zero.

The same construction defines each infinite tail. Prepending a word $w$ to such a tail applies $f_w$ to its value, since the image of the common point belongs to every prefixed interval. Each infinite tail is positive since its first digit $a$ gives a lower bound $1/(a+1)$, and strictly less than one since the next tail is positive. Put $x=[0;a_{n+1},a_{n+2},\ldots]$. Substitution gives
\[
 e_n=q_n\alpha-p_n=\frac{(-1)^n x}{q_n+q_{n-1}x}.
\]
In particular $\alpha\ne p_n/q_n$. If $\alpha=P/Q$ with positive integer $Q$ and integer $P$, its distance from $p_n/q_n$ would be at least $1/(Qq_n)$, contradicting the length bound for $q_n>Q$. Dividing the recurrence for $q_n$ by $q_{n-1}$ and iterating now gives
\[
 \frac{1}{q_n|e_n|}=\frac1x+\frac{q_{n-1}}{q_n}=h_{n+1}.
\]

For $n\ge1$ and $q_n\le q<q_{n+1}$ write
$(p,q)=A(p_n,q_n)+B(p_{n+1},q_{n+1})$ for any integer $p$. The determinant is a unit, so the inverse matrix has integer entries. If $B>0$ then $A<0$, and if $B<0$ then $A>0$. Thus $Ae_n$ and $Be_{n+1}$ have the same sign when $B\ne0$. For $B=0$ one has $A\ge1$. In either case $|q\alpha-p|\ge|e_n|$. The maximum of $(q\|q\alpha\|)^{-1}$ on this block is therefore $h_{n+1}$, attained at $q=q_n$. The blocks cover all sufficiently large denominators since $q_{n+1}>q_n$ for $n\ge1$. Taking their limit superior proves the claim.
\end{proof}
\section{Controlling all other positions}\label{graphs}
From now on the alphabet is $\{1,2,3\}$. On a two-sided word the height at a digit is the digit plus the two infinite tails read outwards, each with initial zero. A digit $1$ or $2$ has height less than $4$, also in the one-sided formula of Lemma~\ref{perron}. We distinguish one occurrence of $3$ as the center.

\subsection{Paths and two pairs of intervals}
An edge $a\xrightarrow{w}b$ of a finite directed graph carries a nonempty word $w$, read as a whole. Every vertex has an incoming and an outgoing edge. Write $K_a$ for the set of continued fractions $[0;\ldots]$ obtained by reading infinite paths from $a$. For a closed interval $I\subseteq[0,1]$, $f_w(I)$ denotes the closed interval with endpoints the two images in increasing order, and $|I|$ denotes its length.

At each vertex use nondegenerate closed intervals $H_a,D_a$ in $J=[1/4,4/5]$ satisfying
\begin{equation}\label{boxes}
 f_w(H_b)\subseteq H_a,\qquad f_{\rev w}(D_a)\subseteq D_b
 \quad (a\xrightarrow{w}b).
\end{equation}
We also use $H_a^*,D_a^*$ satisfying the same inclusions. In either family the forward interval contains $K_a$. Indeed the images of the successive terminal intervals along a path are nested by \eqref{boxes}, and Lemma~\ref{perron} identifies their limit. For a finite path with word $A$ ending at $j$, we call $f_A(H_j)$ its cylinder. The starred intervals bound actual tails, which may extend through the center.

For the starred family, begin with $J$ at each vertex. Replace each interval by the smallest closed interval containing the images of the current terminal intervals along all outgoing edges. Repeat this operation $42$ times for $H^*$. For $D^*$ perform the same $42$ steps on the graph with edges $b\xrightarrow{\rev w}a$. The first images lie in $J$ since $1/(3+4/5)\ge1/4$ and $1/(1+1/4)=4/5$. Inclusion is preserved by taking images and hulls, so successive families decrease. The calculation checks \eqref{boxes} directly for both families.

\subsection{The two kinds of noncentral peaks}
Read finite words $P,Q$ away from the center, followed by paths from $a,b$ respectively. Let
\[
 X=f_P(H_a),\quad Y=f_Q(H_b),\qquad X^*=f_P(H_a^*),\quad Y^*=f_Q(H_b^*).
\]
We require
\begin{equation}\label{past}
 f_{\rev P3}(Y^*)\subseteq D_a^*,\qquad
 f_{\rev Q3}(X^*)\subseteq D_b^*.
\end{equation}
At the start of the first path the inward tail is obtained by reading $\rev P$, the central $3$ and the entire opposite side. Thus \eqref{past} starts the backward inclusion in \eqref{boxes} for the actual inward tails. After any edge $w$ the inward value changes by $f_{\rev w}$. This proves by induction that at each vertex along either path the inward value is in its starred backward interval.

For an occurrence of $3$ on an edge $i\xrightarrow{U3V}j$, the inward and outward tails start with $\rev U$ and $V$. Its height is at most
\begin{equation}\label{edge}
 3+\max f_{\rev U}(D_i^*)+\max f_V(H_j^*).
\end{equation}
Write $B_*$ for the maximum of $4$ and all bounds \eqref{edge}, with one bound for each occurrence.

For a $3$ in $P=U3V$, let $z$ denote the tail read outwards just after that $3$ and let $y$ be the tail on the opposite side of the center. The central height minus the height at this occurrence is exactly
\begin{equation}\label{lead}
 f_{U3}(z)+y-z-f_{\rev U3}(y).
\end{equation}
On $[0,1]$ the identity
$|f_j(x)-f_j(x')|=|x-x'|/((j+x)(j+x'))$
gives a Lipschitz bound $1$ for every digit and $1/9$ for $3$. Both word maps in \eqref{lead} therefore have bound $1/9$. Increasing $z$ by $h>0$ decreases the difference by at least $8h/9$, and increasing $y$ by $h$ raises it by at least $8h/9$. Consequently it suffices to check nonnegativity at
\[
 z=\max f_V(H_a),\qquad y=\min Y.
\]
For each occurrence in $Q$ exchange $(P,a,X)$ and $(Q,b,Y)$. These comparisons hold for every pair of continuation paths.

\subsection{Realizing a limit superior}
\begin{proposition}\label{stitch}
Suppose \eqref{boxes} holds for both families, \eqref{past} holds, and all the prefix differences \eqref{lead} are nonnegative at the indicated endpoints. Suppose also that from every vertex a finite path leads to a loop labelled $2$. Then
\[
 \big(3+f_P(K_a)+f_Q(K_b)\big)\cap[B_*,\infty)\subseteq L ,
\]
where sums of sets are pointwise.
\end{proposition}
\begin{proof}
Fix a number $t$ in the set on the left and two paths realizing it. For each $N\ge1$ follow each path through at least $N$ digits, stopping at an edge end. Continue by a finite path to a $2$-loop and then repeat the loop forever. The resulting two-sided reference word has center height $t_N$ with
$|t_N-t|\le2\delta_N$, where $\delta_N=2^{-2\lfloor N/2\rfloor}$ by Lemma~\ref{perron}. All modified continuations are still paths. Hence every height is at most $\max(B_*,t_N)$ by \eqref{edge} and \eqref{lead}.

Take the finite portion between the starts of the two infinite runs of loop digits, including all connecting words, with the left side in reverse reading order. Retain $N$ more digits $2$ at each end. Concatenate these finite blocks for $N=1,2,\ldots$ in that order. At every position of the unpadded portion, including its two ends, at least $N$ digits on each side agree with the reference word. Lemma~\ref{perron} applies even if the backward tail terminates after the matching digits. The one-sided height at each such position therefore differs from the reference height by at most $2\delta_N$. All padding positions have height below $4$.

Every position of block $N$ has height at most $t+4\delta_N$, and its center has height at least $t-4\delta_N$. Each block is finite and the centers go to infinity. Lemma~\ref{perron} gives $k(\alpha)=t$ for the irrational defined by the concatenation, including when $t=B_*$.
\end{proof}
\section{Recursive coverage by pairs of cylinders}\label{cover}
\subsection{Coordinates and rows}
For $H_a=[l,h]$ and $d\in D_a$ put
\[
 \phi_{a,d}(x)=\frac{(x-l)(1+dh)}{(h-l)(1+dx)},\qquad
 R_0(x)=x,\quad R_1(x)=1-x.
\]
The map $\phi_{a,d}$ is increasing from $H_a$ onto $[0,1]$. It is obtained by subtracting the value at $l$ from $x/(1+dx)$ and dividing by the difference of the values at $h,l$. More generally this normalization gives the same $\phi_{a,d}$ for any nonconstant fractional linear map with denominator proportional to $1+dx$, since the difference of its values at $x,l$ is a constant times $(x-l)/((1+dx)(1+dl))$.

Appending a digit $j$ to such a map by composition on the right changes the denominator, up to a factor, to $j+d+x$. Thus appending $\sigma$ changes $d$ to $f_{\rev\sigma}(d)$. In particular $f_P$ has parameter $f_{\rev P}(0)$. For $a\xrightarrow{\sigma}a'$ write $[p,q]=\phi_{a,d}(f_\sigma(H_{a'}))$ and $c=q-p$. With $\epsilon=|\sigma|\bmod 2$ the normalization gives
\begin{equation}\label{normalize}
 \phi_{a,d}(f_\sigma(x))=p+cR_\epsilon\big(\phi_{a',f_{\rev\sigma}(d)}(x)\big).
\end{equation}
The sign comes from the $|\sigma|$ order reversals. The new parameter lies in $D_{a'}$ by \eqref{boxes}.

Fix positive integers $m,K$ and put $\rho_i=(m/(m+1))^i$ for $0\le i\le K$. A row $(a,b,s,i)$ consists of two vertices in order, a bit $s$ and an index $0\le i<K$. It carries a finite union $T_{absi}$ of closed subintervals of $[0,1]$, possibly empty. The required property of the table is as follows. For every
\begin{equation}\label{params}
 d\in D_a,\qquad e\in D_b,\qquad r\in[\rho_{i+1},\rho_i]
\end{equation}
and every $t\in T_{absi}$ there are $x\in K_a$, $y\in K_b$ with
\begin{equation}\label{rowgoal}
 t=\frac{\phi_{a,d}(x)+rR_s(\phi_{b,e}(y))}{1+r}.
\end{equation}
In the numerator of \eqref{rowgoal} the full coordinate intervals are $[0,1]$ and $[0,r]$, with $r\le1$. The bit records opposite orientations when $s=1$. The paths may depend on all four real parameters $d,e,r,t$.

\subsection{One step}
An action chooses an edge out of $a$ and either an edge out of $b$ or the identity at $b$. Call the new vertices $a',b'$ and denote the word lengths modulo two by $\epsilon$ and $i_2$. The identity leaves the vertex and parameter unchanged and has parity zero. In the two coordinates $\phi_{a,d}$ and $R_s\circ\phi_{b,e}$ let the corresponding image intervals be $[p,q]$ and $[u,v]$, respectively. For the identity the second interval is $[0,1]$. Write
\[
 c=q-p,\qquad w=v-u,\qquad \lambda=rw/c,\qquad
 \eta=s\oplus i_2,
\]
where $\oplus$ denotes addition modulo two. For $0\le z\le1$ put
\begin{equation}\label{proj}
 F_z=\frac{H+rG}{1+r},\qquad
 H=(1-z)p+zq,\quad G=(1-z)u+zv.
\end{equation}
Use the updated parameters of \eqref{normalize} in the order indicated below. The new bit is $\epsilon\oplus\eta$ in both cases.
\[
\begin{array}{c|ccc}
 &\text{vertices}&\text{new ratio}& z\text{ for child target }t'\\ \hline
 \lambda\le1 &(a',b')&\lambda&R_\epsilon(t')\\
 \lambda\ge1 &(b',a')&1/\lambda&R_\eta(t')
\end{array}
\]
Indeed, if the normalized child coordinates before orientation are $X',Y'$, the numerator of \eqref{rowgoal} becomes
$p+ru+cR_\epsilon(X')+rwR_\eta(Y')$. Dividing the last two terms by $c+rw$ gives $z$, since reflecting both summands of a weighted average reflects the average. Substitution gives $t=F_z$. Both descriptions work at equality. The slope of $F_z$ in $z$ is $(c+rw)/(1+r)>0$.

\begin{proposition}\label{return}
Suppose that for every row, every choice in \eqref{params} and every $t$ in that row, a step as above gives a new ratio in $[\rho_K,1]$ and a target $t'$ in a row for the new vertices, bit and ratio, with $t=F_z$. Then \eqref{rowgoal} holds throughout the table.
\end{proposition}
\begin{proof}
For a given target choose such a step and repeat. The possible steps and child rows are finite, and for each the target is determined by inverting the positive affine map and the specified reflection. We can always use the first successful choice in a fixed ordering.

Keep the original coordinate functions $\phi_{a,d}$ and $rR_s\circ\phi_{b,e}$ fixed. In each original tail variable restrict its interval successively to $f_A(H_j)$, where $A$ is the path prefix so far and $j$ its terminal vertex. These intervals are nested by \eqref{boxes}. Their images under the original functions have lengths initially $1,r$. At each step the current lengths in decreasing order are multiplied by $c,w$, then reordered. Equation~\eqref{normalize} shows that their new ratio and directions are exactly those in the table above, up to reversing both directions. By \eqref{proj} the sum of the two images still contains $(1+r)t$, with $r,t$ here the original values. More explicitly, a child target in $[0,1]$ lies in the normalized sum of its two full intervals. Composing all the affine changes back to the original row gives this containment at every depth.

An infinitely extended side has length tending to zero by Lemma~\ref{perron} and the difference formula for its fixed coordinate function. A side extended only finitely often would retain positive length and would eventually be the wider side, which is always extended. Thus both paths are infinite. Their values belong to all the respective nested intervals and the length of the sum tends to zero. This proves \eqref{rowgoal}.
\end{proof}

\subsection{Bounds at a fixed ratio before reordering}\label{corners}
A child ratio constrains the distortions and the parent ratio together. We give a bound that respects this constraint. Order $d$ increasingly. Order $e$ increasingly for $s=0$ and decreasingly for $s=1$. For $0<A\le B$ write
$\clamp_{[A,B]}(r)=\max(A,\min(B,r))$.

\begin{lemma}\label{corner}
For fixed $z\in[0,1]$ and $\lambda>0$ use $r=\clamp_{[A,B]}(\lambda c/w)$ in \eqref{proj}. The resulting value is nondecreasing in each of the ordered distortions. On any distortion interval the minimum of a child width occurs at an endpoint.
\end{lemma}
\begin{proof}
The ratio $\phi_{a,d}(x)/(1-\phi_{a,d}(x))$ for $l<x<h$ equals
\[
 \frac{x-l}{h-x}\frac{1+dh}{1+dl}.
\]
The second factor is increasing, as follows by cross multiplication. On reflection take the reciprocal ratio. In either ordered direction a change multiplies all these ratios by the same $1+t$, $t\ge0$. Thus every coordinate $p$ changes to $T(p)=(1+t)p/(1+tp)$, also for $p=0,1$. The width $c$ changes to $\gamma c$ with
\[
 R=(1+tp)(1+tq),\qquad \gamma=(1+t)/R.
\]
Starting at the first endpoint of a distortion interval, let the last parameter correspond to $t_0$. If both endpoint widths are at least $b_0\ge0$, then $c(1+t)-b_0R$ is nonnegative at $0,t_0$. At an intermediate $t$ its difference from the linear interpolation is $b_0pq\,t(t_0-t)\ge0$ when $t_0>0$. This proves the width assertion, the constant case being immediate.

First omit clipping. Write $H'=(1-z)T(p)+zT(q)$. Under this change $r$ becomes $\gamma r$. Subtracting the old quotient from the new one and multiplying by $(1+r)(1+\gamma r)$ gives
\[
 H'-H+r\big(H'-\gamma H+(\gamma-1)G\big).
\]
Here $T(p)-p=tp(1-p)/(1+tp)\ge0$ and similarly for $q$. Also
$T(p)-\gamma p=T(q)-\gamma q=\gamma tpq$. Since
$R(\gamma-1)=t(1-p-q-tpq)$, the bracket is
\[
 \frac{t}{R}\big((1-G)(1+t)pq+G(1-p)(1-q)\big)\ge0.
\]
This proves the comparison for every positive initial ratio.

Let $C=\clamp_{[A,B]}$. The number $C(\gamma r)$ lies between $C(r)$ and $\gamma C(r)$. Indeed, when $\gamma\ge1$ the first inequality follows by monotonicity, and increasing the clipping endpoints to $\gamma A,\gamma B$ gives the second. Both reverse for $\gamma\le1$. The new quotient at $C(r)$ dominates the old one at $C(r)$ by $H'\ge H$, and the preceding calculation with initial ratio $C(r)$ shows that the new quotient at $\gamma C(r)$ also dominates the old one at $C(r)$. At fixed $H',G$ its change from ratio $r_1$ to $r_2$ equals
$(r_2-r_1)(G-H')/((1+r_1)(1+r_2))$. The comparison thus holds at $C(\gamma r)$ as well.

For the second side write the quotient as $(G+r^{-1}H)/(1+r^{-1})$ and use
$1/C(r)=\clamp_{[1/B,1/A]}(1/r)$. The exchanged formula replaces $\lambda$ by $1/\lambda$. This proves the claim on that side too. The identity step there has constant endpoints.
\end{proof}

For an action, a case specifies the new order and the child row index $j$ for the ratio. Suppose all feasible distortions for a given case lie in a rectangle and $\lambda$ lies in a positive interval. Enclose the parent ratios in $[A,B]$. At a feasible point clipping does nothing. Holding $\lambda$ fixed, move to the lower or upper corner in the ordered coordinates. Lemma~\ref{corner} bounds the true value even when the new corner is infeasible. At either corner $F_z$ is monotone in the clipped ratio, in the direction determined by $G-H$. The two endpoints of the $\lambda$ interval therefore suffice at each corner.
\section{The finite verification}\label{finite}
\subsection{Rational enclosures}
We describe the calculation in real units. The program stores endpoints as integers in the indicated units. Let $D=10^9$, $F=2^{30}$. Write $\lfloor x\rfloor_D=\lfloor Dx\rfloor/D$ and $\lceil x\rceil_D=\lceil Dx\rceil/D$, and similarly with $F$ in place of $D$. Set $L_0=U_0=1$ and
\[
 L_{j+1}=\left\lfloor\frac{mL_j}{m+1}\right\rfloor_D,
 \qquad U_{j+1}=\left\lceil\frac{mU_j}{m+1}\right\rceil_D.
\]
By induction $L_j\le\rho_j\le U_j$. Both sequences are nonincreasing since their entries are grid points. The program checks $L_K>0$. For a parent index $i$ use $A=L_{i+1}$ and $B=U_i$ in the clipping calculation.

Let $H_a=[l,h]$ and $f_{\sigma}(H_{a'})=[x,y]$ for an edge labelled $\sigma$. Subtracting the two normalized coordinates gives
\[
 c(d)=\frac{(y-x)(1+dl)(1+dh)}{(h-l)(1+dx)(1+dy)}.
\]
To check a proposed lower bound $c_-$, test
\[
 (y-x)(1+dl)(1+dh)-c_-(h-l)(1+dx)(1+dy)\ge0
\]
on $D_a$. For an upper bound $c_+$ reverse the sign with $c_+$ in place of $c_-$. To test nonnegativity of $a_2d^2+a_1d+a_0$ check both endpoints and, if $a_2>0$ and $-a_1/(2a_2)$ lies strictly between them, check $4a_2a_0\ge a_1^2$. This follows by completing the square for $a_2>0$ and comparison with the chord for $a_2\le0$. We check $U_K\le c_-\le c_+\le1$ for every edge. Use $w_-,w_+$ for the analogous width bounds on the second side.

Divide each distortion interval into $24$ equal parts. At each division point compute $p,q,q-p$ exactly and round each one down and up in units $1/D$. On a part $[d_0,d_1]$, before any reflection, a lower width bound is the smaller of the two rounded lower widths by Lemma~\ref{corner}. An upper bound is $\lceil q(d_1)\rceil_D-\lfloor p(d_0)\rfloor_D$ by monotonicity. Reflection preserves the width and turns an enclosure $[a_0,a_1]$ into $[1-a_1,1-a_0]$ for the corresponding reflected endpoint.

\subsection{Retaining all possible cases}
A one-sided step has $w=1$. Its child ratio $\min(r/c,c/r)$ is at least $\rho_K$, since $c,r\in[\rho_K,1]$. For a simultaneous step require
\begin{equation}\label{eligible}
 A w_-\ge U_K c_+,\qquad c_-\ge U_K B w_+ .
\end{equation}
The inequalities give $\lambda\ge U_K$ and $1/\lambda\ge U_K$. Discarding an action that fails this sufficient test can only reduce the available choices.

For $0\le j<K$ keep the case only if $[L_{j+1},U_j]$ meets the corresponding interval
\begin{equation}\label{cases}
 \left[\frac{A w_-}{c_+},\frac{B w_+}{c_-}\right]
 \quad\text{in the original order},\qquad
 \left[\frac{c_-}{B w_+},\frac{c_+}{A w_-}\right]
 \quad\text{in the exchanged order}.
\end{equation}
For the identity use $w_-=w_+=1$. The two intervals enclose $\lambda$ and $1/\lambda$ respectively. A binary search skips all indices whose lower endpoint strictly exceeds the upper bound in \eqref{cases}. The scan stops when the upper endpoint is strictly below the lower bound. Monotonicity of $L_j,U_j$ justifies both operations.

Repeat the same intersection test on each distortion part of the first edge, replacing its width bounds by those on that part and leaving the other bounds global. For a second edge repeat with the roles reversed. If no part survives on a required side, omit the case. Otherwise take the interval from the first surviving part's left endpoint to the last one's right endpoint on each side. A true pair of distortions survives both separate tests, so their product rectangle contains all feasible pairs. Equality in the tests always counts as intersection.

\subsection{Inner intervals and the row test}
For a retained case put
\[
 [\lambda_-,\lambda_+]=
 \begin{cases}
 [L_{j+1},U_j] &\text{in the original order},\\
 [1/U_j,1/L_{j+1}] &\text{in the exchanged order}.
 \end{cases}
\]
These are bounds for $\lambda$ in its original definition. At each of the two corners of Section~\ref{corners}, let $c^-,c^+$ and $w^-,w^+$ be the rounded width bounds there. Enclose the clipped ratio by
\[
 r_- = \clamp_{[A,B]}\!\left(\left\lfloor\lambda_- c^-/w^+\right\rfloor_D\right),\qquad
 r_+ = \clamp_{[A,B]}\!\left(\left\lceil\lambda_+ c^+/w^-\right\rceil_D\right).
\]
The division-point lower widths are positive, as checked in the scan. At the upper corner take the upper rounded values of $p,q,u,v$ in their oriented order. For each $r_0\in\{r_-,r_+\}$ use the affine line with values at $0,1$ given by
\[
 \left\lceil\frac{p+r_0u}{1+r_0}\right\rceil_F,\qquad
 \left\lceil\frac{q+r_0v}{1+r_0}\right\rceil_F.
\]
Let $U(z)$ be the larger of the two lines at $z$. At the lower corner use the lower rounded endpoints, round both endpoint values down and take the smaller of the two lines, denoted $L(z)$. The corner argument and the nonnegative weights $1-z,z$ give $L(z)\le F_z\le U(z)$ for every feasible parameter triple in this case.

Reflect each child component as specified after \eqref{proj}, obtaining $[x,y]$. Its image under every feasible map contains
\begin{equation}\label{inward}
 [U(x),L(y)]\qquad\text{if }U(x)<L(y).
\end{equation}
Indeed the two true endpoints are $F_x\le U(x)$ and $F_y\ge L(y)$. Discarding degenerate intervals is harmless. Take the union of \eqref{inward} within a case, intersect these unions over all retained cases of an action, then take the union over actions. An action with no cases contributes nothing. For a point in the resulting set one can choose an action, select any retained case for the actual ratio and order, and invert \eqref{proj} on a witnessing segment. Such a case exists even at a shared endpoint by \eqref{eligible} or the one-sided bound, and by \eqref{cases}. Thus inclusion of each parent row in this set suffices for Proposition~\ref{return}.

Here is the precise inclusion test. All stored components have positive length, as checked by the table parser. Their endpoints are multiples of $1/W$, with $W$ given in Table~\ref{counts}. In units $1/(WF)$ all endpoints in \eqref{inward} are integers, since at $z=k/W$ a line with endpoint values $a/F,b/F$ has scaled value $Wa+k(b-a)$. Process the parent components from left to right. From the current point $x$ in a component ending at $y$, seek an extension to a point greater than $x$ and at most $y$.
\begin{enumerate}
\item For each case of an action, read child intervals in increasing order after reflection. Pass over projected intervals ending at or before $x$. If the next interval starts at or before $x$ and ends strictly after it, use that end. Otherwise this action gives no extension at this attempt.
\item Take the minimum of $y$ and the ends obtained for all cases. This certifies the entire closed interval from $x$ to that minimum. Use the largest successful extension among the actions tried. The simultaneous steps need only be tried when no one-sided action advances.
\item Repeat from the new point. Reject if there is no progress before reaching $y$. Every successful step advances by at least one integer unit. Start the next component at its own left endpoint.
\end{enumerate}
A cursor can keep its position between attempts since $x$ only increases. A segment ending at or before $x$ cannot extend the cover later. Each accepted extension uses an actual segment in every retained case. This proves closed coverage without a tolerance at adjacent endpoints.

\subsection{Access to a row from the center}
For the prefixes in Section~\ref{graphs} require, in addition to \eqref{past},
\begin{equation}\label{entry}
 f_{\rev P}(0)\in D_a,\qquad f_{\rev Q}(0)\in D_b.
\end{equation}
These are the parameters of $f_P,f_Q$. Order $X,Y$ by decreasing length, preferring $X$ at a tie, and order their vertices as $a_0,b_0$. Put $s=(|P|+|Q|)\bmod2$. Select $i$ by the exact inequalities
$\rho_{i+1}\le\min(|X|,|Y|)/\max(|X|,|Y|)\le\rho_i$.
If the prefix of the wider side has parity $j$, a component $I$ of $T_{a_0b_0si}$ gives the interval of central heights
\begin{equation}\label{real}
 3+\min X+\min Y+(|X|+|Y|)R_j(I).
\end{equation}
Indeed $f_P(x)=\min X+|X|R_{|P|\bmod 2}(\phi_{a,f_{\rev P}(0)}(x))$ by the normalization, and likewise for $Q$. Adding the two expressions proves \eqref{real} from \eqref{rowgoal}. All its points at least $B_*$ belong to $L$ by Proposition~\ref{stitch} once the height and loop tests pass.
\section{The three computations}\label{results}
\subsection{Graph and table data}
We identify the three graphs by their vertex counts $52,44,22$. Their file stems in the certificate are \texttt{ladder}, \texttt{p}, \texttt{r169}, respectively. Each edge label is a string over $\{1,2,3\}$. Vertex order is the order in the corresponding \texttt{.cfg} list, starting at zero. Its header is $(n,K,m)$ with $n$ the number of vertices. Each line gives a name followed by the endpoints of $H_a,D_a$, multiplied by $D$. A \texttt{.txt} list associates to each initial character a list of pairs consisting of an edge word and a destination character. In that order the \texttt{.in} list specifies, at each vertex, the actual destination index, word parity and lower and upper bounds for each of $p,q,c$ before reflection, in units $1/D$. The destination's first character and the parity are checked against the word list. This defines every edge, including those with several digits. No assertion about a larger language of admissible words is required.

\begin{table}[ht]
\centering
\caption{Parameters and complete inclusion checks.}\label{counts}
\begin{tabular}{rrrrrrrrr}
\toprule
$n$ & Edges & $m$ & $K$ & $W$ & Rows & Nonempty & Components & Records\\
\midrule
52&142&485&2219&40000&12,000,352&4,868,656&141,724,777&6\\
44&125&485&2219&40000&8,591,968&3,479,784&90,477,756&1,100\\
22&63&130&416&8500&402,688&208,560&863,914&44\\
\bottomrule
\end{tabular}
\end{table}

The header of a \texttt{.body} table is $(n,K,W,m)$. Row $(a,b,s,i)$, using vertex indices, is line number
$(2(an+b)+s)K+i$ counted from zero after the header. The first integer on that line is the component count, followed by the ordered endpoint pairs multiplied by $W$. The table parser checks positive lengths, strict separation, the range $[0,W]$, all $2n^2K$ rows and the end of the file. Each \texttt{.proof} record gives $P,Q,a,b,i$ and a pair of integers for the component before the reflection in \eqref{real}. The verifier checks that this exact pair occurs in the row determined from the record.

\begin{lemma}\label{computed}
In each of the three graphs the retained table satisfies the hypothesis of Proposition~\ref{return}. The corresponding center records satisfy the hypotheses of Proposition~\ref{stitch}. For $n=52,44,22$, respectively, the following closed intervals lie in $L$.
\begin{equation}\label{three}
 [4.334469398088,4.339637493],\qquad
 [4.339637493,4.52],\qquad
 [4.52,4.52079422584].
\end{equation}
\end{lemma}
\begin{proof}
The finite computations use the verifier of Appendix~\ref{source}. Table~\ref{counts} records the numbers checked. The row test succeeds on every component. For $n=52$ the scanner tries simultaneous extensions on $3{,}691{,}753$ rows. The other two tables pass with one-sided extensions alone.

Starting with vertices having a self-loop labelled $2$, repeatedly add all predecessors of the current set. After $j$ rounds this gives precisely those vertices connected to such a loop in at most $j$ edges, by removing the first edge of a path. The three graphs are exhausted after $4,4,2$ rounds. The starred hulls, \eqref{past} and \eqref{entry} pass for every record. The numbers of occurrences in \eqref{edge} are $50,44,20$. The largest bounds in \eqref{edge}, in the same order, are
\begin{align*}
 &\frac{1780558877185596811470766472109987141}{410790505977787557929596418828322691}
 <4.334469398088,\\
 &\frac{16281112948303106062556190781444071036525}{3751721883548325620238386976604721465156}
 <4.339637493,\\
 &\frac{41060090392552861170661910791}{9096602914890030855882987365}<4.52.
\end{align*}
They occur on the edges $\mathtt{M}\xrightarrow{3}\mathtt{X}$,
$\mathtt{G13}\xrightarrow{3}\mathtt{O31}$ and
$\mathtt{B12}\xrightarrow{3}\mathtt{F31}$. For the $4$, $2{,}855$ and $194$ occurrences in the prefixes, the respective minima exceed $0.1345$, $0.0004$ and $0.000049$ in \eqref{lead}.

For each graph separately start at the left endpoint of its interval in \eqref{three}. For each record let $[l,h]$ be the exact interval \eqref{real}. If the current point is $u$, check $l\le u<h$ and replace $u$ by $h$. Induction gives coverage up to the new point. The minima of $u-l$ over all records after the first exceed $8\cdot10^{-6},5\cdot10^{-9},10^{-8}$ respectively. The final points exceed $4.34029247,4.52005861,4.520794225849$, respectively. These inequalities follow by cross multiplication from the rational output. Applying Propositions~\ref{return} and \ref{stitch} proves \eqref{three}.
\end{proof}

\subsection{The lower endpoint}
Table~\ref{six} exhibits all six records for the first interval. The last column rounds \eqref{real} inwards. The first central interval extends below $B_*$, so we use it only from $4.334469398088$ onwards.
\begin{table}[ht]
\centering\small
\caption{The six central intervals for $n=52$. The components are given before reflection.}\label{six}
\begin{tabular}{@{}ccccrrcc@{}}
\toprule
$P$ & $Q$ & $(a,b)$ & $i$ & Row & $WI$ & $j$ & Central interval\\
\midrule
11112&12112&$\mathtt{I,I}$&317&1882029&$[317,36807]$&1&$[4.33245726,4.33542041]$\\
11132&1232&$\mathtt{N,N}$&83&3060084&$[4528,39557]$&0&$[4.33530459,4.33636554]$\\
11123&12221&$\mathtt{E,D}$&53&936471&$[4250,38225]$&1&$[4.33625931,4.33711812]$\\
11122&12222&$\mathtt{A,B}$&744&5182&$[21219,39518]$&1&$[4.33692628,4.33746745]$\\
11122&12221&$\mathtt{A,D}$&345&13659&$[514,38430]$&1&$[4.33745847,4.33883343]$\\
11122&1223&$\mathtt{A,E}$&175&20146&$[1571,38009]$&1&$[4.33878858,4.34029247]$\\
\bottomrule
\end{tabular}
\end{table}

For instance $\mathtt{I}$ has index $8$ and
\[
 H_{\mathtt I}=[264485090,782155616]/10^9,\qquad
 D_{\mathtt I}=[378614764,390774058]/10^9.
\]
The two entries in \eqref{entry} for the first record are $5/13$ and $7/18$. Substitution yields
\[
 X=\left[\frac{323327089}{528461815},\frac{879345527}{1432242545}\right],\qquad
 Y=\left[\frac{528461815}{733596541},\frac{1432242545}{1985139563}\right].
\]
Here $|Y|/|X|=756885494850919175/1456291516819051583$ lies between
$(485/486)^{318}$ and $(485/486)^{317}$ by cross multiplication. The orientation bit is zero and $P$ is odd in length. Thus row $2(8\cdot52+8)\cdot2219+317=1882029$ supplies the reflected interval $[3193,39683]/40000$ in \eqref{real}. Substituting gives the first entry of the last column after inward rounding.

On the edge $\mathtt M\xrightarrow{3}\mathtt X$ the two words $U,V$ of \eqref{edge} are empty. The $42$ iterations give
\[
 \max D^*_{\mathtt M}=\frac{11556522387067378}{14914416684279583},\qquad
 \max H^*_{\mathtt X}=\frac{15413539449230940014}{27543182859493115677}.
\]
Adding $3$ to their sum gives the first peak bound above. Subtracting it from $4.334469398088$ gives
\[
 \frac{26123830783343611196632958175301851}{51348813247223444741199552353540336375000000000}>0.
\]
For comparison, take the $3$ in $P=11132$ in the second record. Here $U=111$, $V=2$ and the critical values are
$z=\max f_2(H_{\mathtt N})=100000000/226448509$ and
$y=\min f_{1232}(H_{\mathtt N})=1785139563/2564485090$.
Since $f_{1113}(x)=(7+2x)/(11+3x)$, the difference in \eqref{lead} is
\[
 (y-z)\left(1-\frac{1}{(11+3z)(11+3y)}\right)>0.
\]

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{computed} all three intervals in \eqref{three} lie in $L$. Consecutive intervals share an endpoint, so their union is $[4.334469398088,4.52079422584]$.
\end{proof}

\par\medskip
\appendix
\section{Certificate and verifier}\label{source}
The file \texttt{Berstein.sage} is an attachment to this PDF and is included verbatim in the \TeX{} source. It contains the graph data, the center records, the table generators and the verifier. The program runs on 64-bit Linux with SageMath and \texttt{g++} supporting C++17, OpenMP and signed 128-bit integers. Put \texttt{g++} on the search path and choose a writable directory with enough space for the tables and permission to run executables. In that directory run
\begin{verbatim}
    TMPDIR="$PWD" OMP_NUM_THREADS=6 sage -python Berstein.sage
\end{verbatim}
Keep assertions enabled. The option \texttt{-{}-keep tables} creates a new directory containing the materialized data. A second run with \texttt{-{}-verify tables} reads only the three proposed \texttt{.body} files from it and recomputes the checks. The option \texttt{-{}-fractions} uses Python's exact rational type and permits the same calculation with \texttt{python3}. The options \texttt{-{}-geometry} and \texttt{-{}-right} are partial tests.

\subsection{Construction and verification}
For the $22$- and $44$-vertex graphs the generator starts with full intervals in selected rows and empty intervals elsewhere. It repeatedly projects one-sided children, takes unions and intersections and rounds components inwards. Starting from the $44$-vertex table, the generator for the $52$-vertex graph copies rows along the vertex maps in the \texttt{.map} files for the stages in \texttt{seeds}. Its intermediate graphs have $52,56,61,55$ vertices. At each stage the old rows may be reduced by intersection with projected children. The last two stages allow simultaneous moves. The auxiliary graphs, choices of initial rows, stopping rules and order of updates serve only to produce finite lists. The proof uses neither convergence of these iterations nor a comparison of path sets on different graphs.

The listings below give the verification routines. The arrays and generation routines are in the attachment. The SageMath routine \texttt{geometry} checks \eqref{boxes}, certifies the input bounds and writes the mesh. The routine \texttt{centers} checks the starred boxes, peaks and interval chains and writes the row requests. The integer kernel reads each table once, checks the requests and then tests all nonempty rows. In \texttt{Box}, the three pairs of fields enclose the left endpoint, right endpoint and width. The maximum of the two affine functions in \texttt{left} bounds the projected left endpoint from above. The minimum of the two in \texttt{right} bounds the right endpoint from below.

Write $\widehat v=Dv$ for a quantity stored on the $1/D$ grid. At either corner, the argument of the floor for $r_-$ in integer units is
\[
 \frac{\widehat{c^-}\widehat{L_{j+1}}}{\widehat{w^+}}
 \quad\text{or}\quad
 \frac{\widehat{c^-}D^2}{\widehat{w^+}\widehat{U_j}},
\]
according to the order. The upper ratio uses $c^+,w^-$ and interchanges $L_{j+1},U_j$. In both cases clipping follows division. For an endpoint pair $p,u$ on the grid, the value to be rounded in units of $1/F$ is
\[
 \frac{F(D\widehat p+\widehat{r_0}\widehat u)}{D(D+\widehat{r_0})}.
\]
These expressions follow by substituting $v=\widehat v/D$. For nonnegative integer $a$ and positive integer $b$, the ceiling of $a/b$ equals the floor of $(a+b-1)/b$ by division with remainder.

The stored component endpoints lie between $0$ and $W$ and fit unsigned $16$-bit integers. The row and component indices are less than $150{,}000{,}000$. The integer reader bounds its accumulator before multiplication by ten. The two-factor products and sums in the scan are bounded by $2D^2+2D$, and the scaled affine values by $WF$, all below $2^{63}$. The three-factor comparisons, divisions for corner ratios and scaled coefficient numerators use signed $128$-bit arithmetic, with absolute values below $2D^3+2D^2(F+1)<2^{93}$. The checks of the original fractions and powers use arbitrary precision. Each worker reads fixed tables and has its own cursors. The two final counts are sums of independent worker counts.

\subsection{Exact rational checks}
\newcommand{\showcode}[2]{\VerbatimInput[firstline=#1,lastline=#2,fontsize=\footnotesize,breaklines=true,breakanywhere=true,baselinestretch=0.88]{\jobname-payload.sage}}
\showcode{1}{178}
\subsection{Integer inclusion check}
\showcode{181}{470}
\subsection{Execution}
\showcode{6229}{6309}

\par
\end{document}